\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\def\@settitle{\begin{center}%
  \baselineskip14\p@\relax
  \bfseries\Large
  \@title
  \end{center}%
}
\def\@setauthors{%
  \begingroup
  \def\thanks{\protect\thanks@warning}%
  \trivlist
  \centering
  \normalsize
  \@topsep30\p@\relax
  \advance\@topsep by -\baselineskip
  \item\relax
  \andify\authors
  \authors
  \endtrivlist
  \endgroup
}
\makeatother

\newcommand{\NN}{\mathbb{N}}

\newcommand{\cP}{\mathcal{P}}

\title[{Unavoidable divisors of $[\xi(3/2)^{n}+1/2]$}]{An unavoidable set of divisors for the nearest integers to $\xi(3/2)^n$}
\author{Ralf Stephan}
\thanks{Institute for Globally Distributed Open Research and Education (IGDORE) \\
MSC 11B83, 11J71, 11A41
}
\hypersetup{
  pdftitle={An unavoidable set of divisors for the nearest integers to xi(3/2)\textasciicircum n},
  pdfauthor={Ralf Stephan}
}

\date{\today}

\begin{document}
\begin{abstract}
We prove that for every real $\xi\ne0$ the sequence of nearest integers
$[\xi(3/2)^n+1/2]$, $n\in\NN$, contains infinitely many elements divisible by
$2$ or by $5$. In particular, for $\xi>0$ infinitely many of these nearest
integers are composite. This is the nearest-integer counterpart of the theorem
of Forman and Shapiro on $[\xi(3/2)^n]$, for which Dubickas and Novikas give
the unavoidable set $\{2,5,7,11\}$; for nearest integers two primes suffice.
The proof follows the method of Dubickas and Novikas: if $2$ and $5$ divide
only finitely many terms, the sequence of operations is forced to become
$(A^2B^2)^\infty$, which is impossible by their Lemma~2. All results are
machine-verified in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}

Let $\xi$ be a real number and $a>1$ a rational noninteger number. Forman and
Shapiro \cite{FS67} proved that $[(3/2)^n]$ and $[(4/3)^n]$ are composite for
infinitely many $n$, and Dubickas and Novikas \cite{DN05} sharpened this by
exhibiting explicit finite \emph{unavoidable} sets of divisors: by
\cite[Thm.~1]{DN05}, for every $\xi>0$ the set $[\xi(3/2)^n]$, $n\in\NN$,
contains infinitely many elements divisible by at least one of $2,5,7,11$.
Following \cite{DN05} we write $[z+1/2]$ for the nearest integer to $z$.
For nearest integers, \cite[Thm.~4]{DN05} treats the cases $a=7$, $5/3$ and
$7/5$; the case $a=3/2$ does not appear there, nor in the account of shifted
integer parts in \cite[\S1.6]{Nov12}. We settle it.

\begin{theorem}\label{thm:main}
Let $\xi\ne0$ be a real number. Then the set $[\xi(3/2)^n+1/2]$, $n\in\NN$,
contains infinitely many elements divisible by $2$ or $5$.
\end{theorem}

\begin{corollary}\label{cor:composite}
Let $\xi>0$ be a real number. Then the set $[\xi(3/2)^n+1/2]$, $n\in\NN$,
contains infinitely many composite numbers.
\end{corollary}

\begin{proof}
Since $\xi(3/2)^n\to\infty$ and $|[z+1/2]-z|\le1/2$, we have
$[\xi(3/2)^n+1/2]>5$ for all sufficiently large $n$. Such an element that is
divisible by $2$ or $5$ is composite, so the claim follows from
Theorem~\ref{thm:main}.
\end{proof}

Thus $\{2,5\}$ is an unavoidable set for nearest integers at $a=3/2$. It is a
proper subset of the set $\{2,5,7,11\}$ of \cite[Thm.~1]{DN05} for integer
parts. The reason is visible in Lemma~\ref{lem:ops} below: for the shift
$1/2$ the two operations divide $[0,1)$ into two halves, and the intervals in
Lemma~\ref{lem:ops} show at once that neither $A^3$ nor $B^3$ can occur. For
integer parts ($\nu=0$), by contrast, $B$ can be repeated arbitrarily often.

\begin{remark}\label{rem:scope}
(i) Theorem~\ref{thm:main} asserts nothing about the gaps between consecutive
$n$ with $\gcd([\xi(3/2)^n+1/2],10)>1$. The argument below leaves the periodic
pattern $(A^2B^2)^\infty$ to be excluded by Lemma~\ref{lem:dn}. Lemma~\ref{lem:dn}
is a statement about the whole tail of the sequence, not about a window of
bounded length.\footnote{Computations, which are not part of the formal
verification, exhibit values of $\xi$ for which the first $9$, $33$, $129$
and $513$ nearest integers are all prime to $10$.}

(ii) Computations, which are not part of the formal verification, suggest that
the method cannot be run with fewer primes. With a single prime it fails, and
among the pairs $\{2,\ell\}$ with $\ell\le19$ only $\ell=5$ gives a
contradiction.
\end{remark}

\section{Preliminaries}

Following \cite[\S2]{DN05} with $a=3/2$ and shift $\nu=1/2$, put, for $n\in\NN$,
\[
x_n=[\xi(3/2)^n+1/2],\quad y_n=\{\xi(3/2)^n+1/2\}\in[0,1),\quad
s_n=2x_{n+1}-3x_n
\]
From $\tfrac32(x_n+y_n-\tfrac12)=x_{n+1}+y_{n+1}-\tfrac12$ we obtain
\begin{equation}\label{eq:s}
s_n=3y_n-2y_{n+1}-\tfrac12 ,
\end{equation}
so $s_n\in S(3/2,1/2)=\{-2,-1,0,1,2\}$. The only external input is Lemma~2
of \cite{DN05}.

\begin{lemma}[{Dubickas--Novikas \cite[Lemma~2]{DN05}}]\label{lem:dn}
Let $a=b/c>1$ with $b>c>1$ coprime integers, let $\xi\ne0$ and $\nu$ be real,
and let $s_n=cx_{n+1}-bx_n$ with $x_n=[\xi a^n+\nu]$. Then the sequence
$s_0,s_1,s_2,\dots$ is not eventually periodic.
\end{lemma}

\begin{remark}
In \cite{DN05} the lemma is stated for $\xi>0$. The proof given there uses
only $\xi\ne0$, and so does ours. Write $e_n=x_n-\xi a^n=\nu-y_n$. If $s$ has
period $\ell$ from some point on, then along each residue class modulo $\ell$
the bounded sequence $e_n$ satisfies an affine recursion with multiplier
$a^\ell>1$, so it is constant. Hence $y_n$ is eventually periodic. Then the
integers $x_{n+\ell}-x_n=\xi a^n(a^\ell-1)$, for all large $n$, force $\xi=0$
by coprimality of $b$ and $c$, as in \cite[Lemma~1]{DN05}.
\end{remark}

\begin{lemma}\label{lem:ops}
If $x_n$ is odd, then $s_n\in\{-1,1\}$. More precisely, exactly one of the
following two operations takes place:
\[
\begin{array}{llll}
A:\ & x\mapsto (3x-1)/2, & y\mapsto (6y+1)/4, & [0,1/2)\to[1/4,1);\\[2pt]
B:\ & x\mapsto (3x+1)/2, & y\mapsto (6y-3)/4, & [1/2,1)\to[0,3/4).
\end{array}
\]
The operation is $A$ (that is, $s_n=-1$) if and only if $y_n<1/2$.
\end{lemma}

\begin{proof}
From $2x_{n+1}=3x_n+s_n$ we get $s_n\equiv x_n\pmod 2$, so $s_n=\pm1$. By
\eqref{eq:s}, $s_n=1$ requires $y_n\ge1/2$ (since $y_{n+1}\ge0$) and
$s_n=-1$ requires $y_n<1/2$ (since $y_{n+1}<1$). The formulas for $x_{n+1}$
and $y_{n+1}$ follow from the definition of $s_n$ and \eqref{eq:s}.
\end{proof}

From now on assume, contrary to Theorem~\ref{thm:main}, that there is $N$
such that $x_n$ is divisible neither by $2$ nor by $5$ for every $n\ge N$.
Since $2^{-1}\equiv3\pmod5$, the operations act on residues modulo $5$ as
$r\mapsto4r+3s$. In the notation of \cite[\S2]{DN05}, where $(k|$ means that
residue $k$ is mapped to $0$,
\[
A=(1)(34)(2|,\qquad B=(12)(4)(3| \pmod 5.
\]
Hence the classes $\{1,2\}$ and $\{3,4\}$ are invariant. Since no $x_n$ with
$n\ge N$ is divisible by $5$, Lemma~\ref{lem:ops} gives the following window
constraints for $n\ge N$:
\begin{equation}\label{eq:win}
x_n\equiv2\ (\mathrm{mod}\ 5)\ \Longrightarrow\ y_n\ge1/2,\qquad
x_n\equiv3\ (\mathrm{mod}\ 5)\ \Longrightarrow\ y_n<1/2 .
\end{equation}

\section{Proof of Theorem~\ref{thm:main}}

The three lemmas below hold under the standing assumption that $x_n$ is prime
to $10$ for all $n\ge N$. Each applies to every $n\ge N$.

\begin{lemma}\label{lem:funnel}
If $y_n<3/8$ and $x_n\equiv1$ or $4\pmod5$, then $5/54\le y_n<1/6$.
\end{lemma}

\begin{proof}
Suppose $1/6\le y_n<3/8$. Then the operation is $A$ and
$y_{n+1}\in[1/2,13/16)$, so the next operation is $B$. If $x_n\equiv1$, the
residues are $1\to1\to2$ and $y_{n+2}<15/32<1/2$, contradicting
\eqref{eq:win}. If $x_n\equiv4$, then $x_{n+1}\equiv3$ while $y_{n+1}\ge1/2$,
again contradicting \eqref{eq:win}.

Suppose $0\le y_n<5/54$. The operations are forced to be $AAB$, with
$y_{n+1}\in[1/4,7/18)$, $y_{n+2}\in[5/8,5/6)$ and $y_{n+3}\in[3/16,1/2)$. If
$x_n\equiv1$, the residues are $1\to1\to1\to2$, and $y_{n+3}<1/2$
contradicts \eqref{eq:win}. If $x_n\equiv4$, the residues are
$4\to3\to4\to4$. The next operation is then $A$, which gives
$x_{n+4}\equiv3$ and $y_{n+4}\ge17/32>1/2$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:block}
If $5/54\le y_n<1/6$ and $x_n\equiv1$ or $4\pmod5$, then the next four
operations are $A^2B^2$, that is,
$(s_n,s_{n+1},s_{n+2},s_{n+3})=(-1,-1,1,1)$. Moreover $y_{n+4}<3/8$ and
$x_{n+4}\equiv x_n\pmod5$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:ops} the values $y_{n+1}\in[7/18,1/2)$,
$y_{n+2}\in[5/6,1)$, $y_{n+3}\in[1/2,3/4)$ and $y_{n+4}\in[0,3/8)$ are
successively forced. The residues run through $1\to1\to1\to2\to1$ or
$4\to3\to4\to4\to4$.
\end{proof}

\begin{lemma}\label{lem:entry}
There is $M\ge N$ with $y_M<3/8$ and $x_M\equiv1$ or $4\pmod5$.
\end{lemma}

\begin{proof}
If $x_N\equiv2$ (resp.\ $3$), then \eqref{eq:win} forces the operation $B$
(resp.\ $A$), and $x_{N+1}\equiv1$ (resp.\ $4$). So we may start at a residue
$1$ or $4$. From residue $1$ the possible patterns are $B$, $AB$ and $AAB$.
Each one reaches residue $2$ with $y<3/4$, and one forced $B$ then lands in
$[0,3/8)$ at residue $1$. From residue $4$ the possible patterns are $B$ and
$AAB$, the latter because after $A$ the residue $3$ forces another $A$ by
\eqref{eq:win}. If this does not already give $y<3/8$, the orbit is at residue
$4$ with $y\in[3/8,3/4)$. There $A$ is excluded, since it would lead to residue
$3$ with $y\ge13/16$. So one more $B$ lands in $[0,3/8)$ at residue $4$. In
every case $M\le N+5$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $M$ as in Lemma~\ref{lem:entry}. Lemmas~\ref{lem:funnel}
and~\ref{lem:block}, applied alternately at $M,M+4,M+8,\dots$, show by
induction that the sequence of operations from $M$ on is $(A^2B^2)^\infty$.
So $s_n$ is periodic with period $4$ for $n\ge M$, which contradicts
Lemma~\ref{lem:dn}. Hence for every $N$ there is $n\ge N$ with $2\mid x_n$ or
$5\mid x_n$.
\end{proof}

\begin{remark}
As in \cite[\S\S3--6]{DN05}, the proof combines arithmetic modulo the primes of
$\cP$ with interval arithmetic on the fractional parts $y_n$. Here the
interaction is unusually tight. Modulo $5$, each operation is forbidden at
exactly one residue ($A$ at $2$, $B$ at $3$). Since the operation is a function
of $y_n$, each forbidden residue becomes a window constraint \eqref{eq:win} on
$y_n$.
\end{remark}

\appendix
\section{Formal verification}
\sloppy

All statements of this note are proved in Lean~4 with Mathlib in the files
\texttt{DubC2/NearestStep.lean}, \texttt{DubC2/ProductState.lean},
\texttt{DubC2/NearestCert.lean} and \texttt{DubC2/Nearest.lean}, with
Lemma~\ref{lem:dn} in \texttt{Z32/DubickasWord.lean}, available in the Github
repository \texttt{https://github.com/rwst/lean-code}.

\end{document}